\documentclass[10pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,booktabs,graphicx,tikz}
\usepackage[letterpaper,left=1.12in,right=1.12in,top=.87in,bottom=.91in]{geometry}
\usepackage[colorlinks=true,linkcolor=upper,citecolor=upper,urlcolor=upper]{hyperref}
\definecolor{ink}{HTML}{172F46}
\definecolor{upper}{HTML}{006D67}
\definecolor{lower}{HTML}{314F9B}
\definecolor{middle}{HTML}{AC4214}
\definecolor{rulegrey}{HTML}{BFCBCC}
\definecolor{soft}{HTML}{E7F4F1}
\tikzset{strand/.style={ink,line width=1.25pt,line cap=round,line join=round},
 high/.style={strand,upper,preaction={draw=white,line width=4.3pt}},
 tag/.style={font=\footnotesize,inner sep=1pt,text=ink},
 labelink/.style={font=\scriptsize,inner sep=.5pt,text=middle}}
\newcommand{\initialGrid}{%
\begin{tikzpicture}[x=17.2pt,y=17.2pt]
\draw[strand,rounded corners=4pt,line width=1.7pt] (3,4)--(3,0)--(4,0)--(4,7)--(2,7)--(2,3)--(6,3)--(6,6)--(0,6)--(0,2)--(5,2)--(5,5)--(1,5)--(1,1)--(7,1)--(7,4)--cycle;
\fill[white] (4,4) circle(2.75pt);
\draw[strand,ink,line width=1.7pt] (3.76,4)--(4.24,4);
\node[labelink,text=ink] at (4.35,3.65) {A};
\fill[white] (3,3) circle(2.75pt);
\draw[strand,ink,line width=1.7pt] (2.76,3)--(3.24,3);
\node[labelink,text=ink] at (3.35,2.65) {B};
\fill[white] (6,4) circle(2.75pt);
\draw[strand,ink,line width=1.7pt] (6,3.76)--(6,4.24);
\node[labelink,text=ink] at (6.35,3.65) {C};
\fill[white] (3,2) circle(2.75pt);
\draw[strand,ink,line width=1.7pt] (3,1.76)--(3,2.24);
\node[labelink,text=ink] at (3.35,1.65) {D};
\fill[white] (5,4) circle(2.75pt);
\draw[strand,ink,line width=1.7pt] (4.76,4)--(5.24,4);
\node[labelink,text=ink] at (5.35,3.65) {E};
\fill[white] (3,1) circle(2.75pt);
\draw[strand,middle,line width=1.7pt] (2.76,1)--(3.24,1);
\node[labelink,text=middle] at (3.35,0.65) {F};
\fill[white] (4,3) circle(2.75pt);
\draw[strand,ink,line width=1.7pt] (3.76,3)--(4.24,3);
\node[labelink,text=ink] at (4.35,2.65) {G};
\fill[white] (4,6) circle(2.75pt);
\draw[strand,ink,line width=1.7pt] (3.76,6)--(4.24,6);
\node[labelink,text=ink] at (4.35,5.65) {H};
\fill[white] (4,2) circle(2.75pt);
\draw[strand,ink,line width=1.7pt] (4,1.76)--(4,2.24);
\node[labelink,text=ink] at (4.35,1.65) {I};
\fill[white] (4,5) circle(2.75pt);
\draw[strand,ink,line width=1.7pt] (3.76,5)--(4.24,5);
\node[labelink,text=ink] at (4.35,4.65) {J};
\fill[white] (4,1) circle(2.75pt);
\draw[strand,middle,line width=1.7pt] (3.76,1)--(4.24,1);
\node[labelink,text=middle] at (4.35,0.65) {K};
\fill[white] (2,6) circle(2.75pt);
\draw[strand,ink,line width=1.7pt] (2,5.76)--(2,6.24);
\node[labelink,text=ink] at (2.35,5.65) {L};
\fill[white] (5,3) circle(2.75pt);
\draw[strand,ink,line width=1.7pt] (4.76,3)--(5.24,3);
\node[labelink,text=ink] at (5.35,2.65) {M};
\fill[white] (2,5) circle(2.75pt);
\draw[strand,ink,line width=1.7pt] (1.76,5)--(2.24,5);
\node[labelink,text=ink] at (2.35,4.65) {N};
\fill[white] (1,2) circle(2.75pt);
\draw[strand,ink,line width=1.7pt] (1,1.76)--(1,2.24);
\node[labelink,text=ink] at (1.35,1.65) {O};
\end{tikzpicture}}
\newcommand{\stripdrawing}{%
\begin{tikzpicture}[x=38pt,y=38pt]
\fill[soft] (-.289,.5)--(1.38,.5)--(.802,-.5)--(.289,-.5)--cycle;
\draw[strand] (-1.05,.5)--(2.14,.5) (-1.05,-.5)--(2.14,-.5);
\draw[ink,dashed] (-1.05,0)--(2.14,0);
\draw[strand,upper] (-.289,.5)--(.289,-.5) (.802,-.5)--(1.38,.5);
\fill (0,0) circle(1.55pt) (1.091,0) circle(1.55pt);
\node[tag,above] at (-.289,.53) {fold $i-1$};
\node[tag,above] at (1.38,.53) {fold $i$};
\node[tag] at (.545,.23) {$i$};
\draw[<->,ink] (-1.27,-.5)--node[tag,left] {$1$}(-1.27,.5);
\draw[<->,ink] (0,-.75)--node[tag,below] {$q_i/\sqrt3$}(1.091,-.75);
\begin{scope}[xshift=188pt]
\fill[soft] (.289,-.5)--(-.289,.5)--(1.38,.5)--(.802,-.5)--cycle;
\draw[strand] (.289,-.5)--(.802,-.5) (-.289,.5)--(1.38,.5);
\draw[strand,upper] (-.289,.5)--(.289,-.5) (.802,-.5)--(1.38,.5);
\draw[strand,->] (0,0)--(.74,0);
\draw[strand] (.67,0)--(1.091,0);
\draw[strand,->] (1.091,0)--(.618,.82);
\fill (0,0) circle(1.55pt) (1.091,0) circle(1.55pt);
\node[tag,below left] at (0,0) {$C_{i-1}$};
\node[tag,right] at (1.22,0) {$C_i$};
\node[tag,above] at (.48,0) {$E_i$};
\node[tag,above right] at (.62,.75) {$E_{i+1}$};
\node[tag,below] at (1,-.65) {reflected direction};
\end{scope}
\end{tikzpicture}}
\newcommand{\bridge}[5]{%
\begin{scope}[yshift={-#1*32pt}]
\draw[upper,line width=1pt] (#2,0) .. controls (#2,{.95*#4}) and (#3,{.95*#4}) .. (#3,0);
\fill[upper] (#2,0) circle(1.45pt) (#3,0) circle(1.45pt);
\node[labelink,fill=white] at ({(#2+#3)/2},{.7125*#4}) {#5};
\end{scope}}
\newcommand{\arcdrawing}{%
\begin{tikzpicture}[x=26pt,y=11pt]
\foreach \x in {0,...,11}{\node[tag] at (\x,3.1) {\x};}
\node[tag,left] at (-.35,3.1) {rank};
\foreach \i in {0,1,2}{%
\begin{scope}[yshift={-\i*32pt}]
\draw[rulegrey] (0,0)--(11,0);
\foreach \x in {0,...,11}{\fill[rulegrey] (\x,0) circle(1.15pt);}
\node[tag,left] at (-.35,0) {side \i};
\end{scope}}
\arcRows
\end{tikzpicture}}
\newcommand{\turn}[4]{%
\draw[strand] (.05,#2)--(#1,#2)--(#1,4.94);
\fill[upper] (#1,#2) circle(1.7pt);
\draw[ink,->,line width=1pt] (.05,#2)--(.52,#2);
\draw[ink,->,line width=1pt] (#1,4.45)--(#1,4.99);
\node[tag,left] at (-.04,#2) {#3};
\node[tag,above] at (#1,5.06) {#4};}
\newcommand{\showX}[4]{%
\fill[white] (#1,#2) circle(3pt);
\ifnum#4=1
 \draw[strand] ({#1-.24},#2)--({#1+.24},#2);
\else
 \draw[strand] (#1,{#2-.24})--(#1,{#2+.24});
\fi
\node[labelink] at ({#1+.32},{#2-.32}) {#3};}
\newcommand{\corners}{%
\begin{tikzpicture}[x=18pt,y=17pt]\cornerData\end{tikzpicture}}

\newcommand{\framepair}{%
\path[use as bounding box] (-30,-20) rectangle (104,20);
\draw[->,ink] (31,0)--(43,0);}
\newcommand{\bigonpair}[3]{%
\begin{tikzpicture}[x=1pt,y=.94pt,baseline=-2.5pt]
\framepair
\begin{scope}[yscale=#3]
\draw[strand,lower,->] (-23,-12) .. controls (-8,13.6) and (8,13.6) .. (23,-12);
\draw[strand,lower,->] (51,-12)--(97,-12);
\draw[high,->] (-23,0)--(23,0);
\draw[strand,upper,->] (51,0)--(97,0);
\node[labelink] at (-18,7) {#1};
\node[labelink] at (18,7) {#2};
\end{scope}
\end{tikzpicture}}
\newcommand{\curlpair}{%
\begin{tikzpicture}[x=1pt,y=.94pt,baseline=-2.5pt]
\framepair
\draw[strand,upper,->] (-22,-10) .. controls (-12,-10) and (-8,-8) .. (0,0)
 .. controls (20,21) and (-20,21) .. (0,0)
 .. controls (8,-8) and (12,-10) .. (22,-10);
\draw[high] (-3,-3)--(3,3);
\node[labelink] at (10,1) {A};
\draw[strand,upper,->] (52,-10)--(96,-10);
\end{tikzpicture}}
\newcommand{\lowpair}{%
\draw[strand,lower,->] (-17,-16)--(17,16);
\draw[high,middle,->] (17,-16)--(-17,16);}
\newcommand{\slidepair}[3]{%
\begin{tikzpicture}[x=1pt,y=.94pt,baseline=-2.5pt]
\framepair
\lowpair
\draw[high,->] (-27,0) .. controls (-20,0) and (-20,-8) .. (-15,-8)
 --(15,-8) .. controls (20,-8) and (20,0) .. (27,0);
\node[labelink] at (-6.4,-14.5) {#1};
\node[labelink] at (6.4,-14.5) {#2};
\node[labelink] at (0,8.3) {#3};
\begin{scope}[xshift=74pt]
\lowpair
\draw[high,->] (-27,0) .. controls (-20,0) and (-20,8) .. (-15,8)
 --(15,8) .. controls (20,8) and (20,0) .. (27,0);
\node[labelink] at (-6.4,14.5) {#2};
\node[labelink] at (6.4,14.5) {#1};
\node[labelink] at (0,-8.3) {#3};
\end{scope}
\end{tikzpicture}}
\newcommand{\terminal}{%
\begin{tikzpicture}[x=22pt,y=22pt]
\draw[upper,line width=2.1pt,rounded corners=6pt] (2,4)--(4,4)--(4,1)--(1,1)
 --(1,3)--(3,3)--(3,2)--(0,2)--(0,0)--(2,0)--cycle;
\foreach \x/\y in {1/2,2/3,2/1}{
\draw[white,line width=6pt] (\x,{\y-.27})--(\x,{\y+.27});
\draw[upper,line width=2.1pt] (\x,{\y-.33})--(\x,{\y+.33});}
\draw[white,line width=6pt] (1.73,2)--(2.27,2);
\draw[upper,line width=2.1pt] (1.67,2)--(2.33,2);
\foreach \x/\y/\d in {1/1.5/90,1.5/3/0,3/2.5/-90,1.5/2/180,1/0/0,2/1.5/90,2/2.5/90,3/1/180}{
\begin{scope}[shift={(\x,\y)},rotate=\d]
\fill[upper] (.16,0)--(-.12,.117)--(-.12,-.117)--cycle;
\end{scope}}
\foreach \x/\y/\t in {0.68/1.48/1,1.5/3.34/2,3.37/2.49/3,1.47/2.35/4,1/-.33/5,2.33/1.5/6,2.33/2.52/7,3/.67/8}
 {\node[labelink] at (\x,\y) {\t};}
\foreach \x/\y/\t in {.65/2.35/M,2.3/3.35/L,1.66/1.65/J,2.34/.67/N}
 {\node[tag] at (\x,\y) {\t};}
\end{tikzpicture}}

\newcommand{\layerList}{4,8,3,7,2,9,1,0,5,10,6,11}
\newcommand{\sumA}{7722}
\newcommand{\initialWord}{cEAbDfkIgajhLnBGMCHlodimeJNOFK}
\newcommand{\lastWord}{jLnMlJmN}
\newcommand{\finalWord}{MlJmNjLn}
\newcommand{\positive}{CDGKMNO}
\newcommand{\finalPD}{(4,2,5,1),\quad (8,6,1,5),\quad (6,3,7,4),\quad (2,7,3,8)}
\newcommand{\ScaleDen}{193050}
\newcommand{\gapDen}{12870}
\newcommand{\gapRatio}{15}
\newcommand{\middleCount}{28}
\newcommand{\rankRows}{%
$i$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 \\
$h_i$ & 7 & 6 & 4 & 2 & 0 & 8 & 10 & 3 & 1 & 5 & 9 & 11 \\
$a_i$ & 505 & 755 & 531 & 775 & 539 & 693 & 605 & 637 & 679 & 577 & 717 & 709 \\
$d_i$ & 1214 & 1260 & 1286 & 1306 & 1314 & 1232 & 1298 & 1242 & 1316 & 1256 & 1294 & 1426 \\
}
\newcommand{\arcRows}{%
\bridge{0}{6}{7}{1}{0}
\bridge{0}{0}{2}{1}{3}
\bridge{0}{3}{10}{3}{6}
\bridge{0}{5}{9}{2}{9}
\bridge{1}{4}{6}{1}{1}
\bridge{1}{0}{8}{2}{4}
\bridge{1}{1}{3}{1}{7}
\bridge{1}{9}{11}{1}{10}
\bridge{2}{2}{4}{1}{2}
\bridge{2}{8}{10}{1}{5}
\bridge{2}{1}{5}{2}{8}
\bridge{2}{7}{11}{2}{11}
}
\newcommand{\cornerData}{%
\begin{scope}[xshift=0pt]
\node[font=\small] at (2.2,6.15) {Side $0$};
\turn{1}{1}{0}{1}
\turn{4}{4}{3}{4}
\turn{3}{2}{6}{7}
\turn{2}{3}{9}{10}
\showX{1}{4}{A}{-1}
\showX{1}{2}{C}{1}
\showX{1}{3}{E}{-1}
\showX{3}{4}{H}{-1}
\showX{2}{4}{J}{-1}
\end{scope}
\begin{scope}[xshift=119pt]
\node[font=\small] at (2.2,6.15) {Side $1$};
\turn{4}{4}{1}{2}
\turn{1}{1}{4}{5}
\turn{2}{2}{7}{8}
\turn{3}{3}{10}{11}
\showX{1}{4}{B}{-1}
\showX{2}{4}{D}{1}
\showX{3}{4}{F}{-1}
\showX{1}{2}{L}{-1}
\showX{1}{3}{N}{1}
\showX{2}{3}{O}{1}
\end{scope}
\begin{scope}[xshift=238pt]
\node[font=\small] at (2.2,6.15) {Side $2$};
\turn{1}{1}{2}{3}
\turn{3}{4}{5}{6}
\turn{2}{3}{8}{9}
\turn{4}{2}{11}{0}
\showX{1}{4}{G}{1}
\showX{1}{3}{I}{-1}
\showX{1}{2}{K}{1}
\showX{2}{4}{M}{1}
\end{scope}
}
\newcommand{\moveRows}{%
1 & II & \bigonpair{F}{K}{-1} & \ttfamily FK fk & \ttfamily cEAbDIgajhLnBGMCHlodimeJNO \\
2 & II & \bigonpair{D}{I}{1} & \ttfamily DI di & \ttfamily cEAbgajhLnBGMCHlomeJNO \\
3 & II & \bigonpair{B}{G}{-1} & \ttfamily BG bg & \ttfamily cEAajhLnMCHlomeJNO \\
4 & I & \curlpair & \ttfamily Aa & \ttfamily cEjhLnMCHlomeJNO \\
5 & III & \slidepair{M}{C}{E} & \ttfamily MC cE me & \ttfamily EcjhLnCMHloemJNO \\
6 & II & \bigonpair{O}{E}{1} & \ttfamily OE oe & \ttfamily cjhLnCMHlmJN \\
7 & III & \slidepair{C}{M}{J} & \ttfamily CM cj mJ & \ttfamily jchLnMCHlJmN \\
8 & II & \bigonpair{C}{H}{1} & \ttfamily CH ch & \ttfamily jLnMlJmN \\
}
\newcommand{\extraRows}{%
$5_{2}$ & 12 & $4\sqrt3$ & $3/105850$ & 15 & 2 & 4 & 1 \\
$6_{1}$ & 15 & $5\sqrt3$ & $27/518980$ & 24 & 4 & 7 & 15 \\
$7_{2}$ & 15 & $5\sqrt3$ & $61/1391620$ & 28 & 5 & 8 & 12 \\
$7_{4}$ & 15 & $5\sqrt3$ & $89/2292830$ & 28 & 3 & 9 & 11 \\
$9_{46}$ & 15 & $5\sqrt3$ & $35/518332$ & 24 & 3 & 6 & 13 \\
$10_{145}$ & 15 & $5\sqrt3$ & $63/1969430$ & 28 & 4 & 7 & 13 \\
}
\newcommand{\censusRows}{%
9 & 1486 & 4452 & 6 & 0 & 0 & 4458 \\
12 & 93132 & 276228 & 2808 & 288 & 72 & 279396 \\
}
\newcommand{\appendixRows}{%
\entry{5_{2}}{7+}{NIOCD}{oCdIcOnDiN}
\values{p}{2 6 1 10 5 9 4 8 3 0 7 11}
\values{a}{560 808 654 722 658 726 686 676 742 608 788 840}
\values{R}{FK/fk HL/hl JM/jm AB/ab Gg EN/nO/oe Ee}
\entry{6_{1}}{6+P}{MHEDNO}{EdHoNmDeMnOh}
\values{p}{2 6 5 10 13 3 14 11 4 12 9 1 8 0 7}
\values{a}{10505 15005 9215 14681 9763 13685 12117 11457 12223 12527 11539 12185 12143 11465 13133}
\values{R}{AE/Qe/qa AG/Sg/sa AB/Ib/ia AC/ca Bd/DK/kb Ij/JP/pi JK/kj BH/hO/ob BF/fM/mb Bb DW/Gd/wg}
\values{}{GH/Xg/hx GF/fg PW/ps/wS VW/wv IN/nT/ti ST/ts IL/lR/ri Ii Qu/UP/pq QR/rq pP LU/ul}
\values{}{MX/Ox/mo XM/mN/nx Xx}
\entry{7_{2}}{3+}{FSXCZDP}{dXfPsFxDcZpSzC}
\values{p}{2 6 9 1 8 13 5 12 4 11 3 0 10 14 7}
\values{a}{14845 12545 16155 11021 16103 11625 17657 10997 16163 12667 14679 12525 14683 13605 13473}
\values{R}{OT/ot QV/qv GH/gh $\Psi$$\Omega$/$\psi$$\omega$ IJ/ij KA/ka MN/nR/rm Mm CB/Lb/cl LP/Xp/xl LN/nl Fy/YB/fb}
\values{}{BY/Eb/ey UY/uy BC/cD/db Bb SW/rs/wR Ef/FR/re rR EP/Sp/se Ee Xz/ZW/wx XC/cW/xw DW/Xd/wx}
\values{}{wW}
\entry{7_{4}}{14+P}{QRPSDNO}{dNoRqPsOnDrSpQ}
\values{p}{2 6 1 13 10 5 9 12 4 11 8 3 0 7 14}
\values{a}{14441 15541 16151 14017 16099 14221 17653 12393 17959 12063 18475 11521 18879 12801 17069}
\values{R}{AB/ab KL/kl TU/tu MC/mN/nc VC/vc Ew/WD/ed EF/ef XY/yZ/zx Xx OY/Po/yp WY/yw GR/Ir/gi}
\values{}{Gs/IS/ig IJ/ij GH/gh DO/Md/mo MN/nO/om Mm Q$\Psi$/qR/$\psi$r PR/Zp/zr Z$\Psi$/z$\psi$ Pq/Q$\Omega$/$\omega$p $\omega$$\Omega$}
\entry{9_{46}}{14+H}{VPLSWCTED}{cPdELspCwTeDtvSlVW}
\values{p}{0 5 10 2 9 1 8 13 3 6 14 7 11 4 12}
\values{a}{6581 10081 7091 10157 8439 9361 7193 9933 6699 10003 8215 8461 9219 7541 10609}
\values{R}{Bd/DO/bo BI/bi NO/no Du/FU/fd FK/fk RU/ru Dw/HW/hd HM/hm Cs/GS/cg Pg/SG/ps XG/xg}
\values{}{QT/Vt/qv Qw/VW/vq Ed/QD/eq Qq De/EA/ad aA JT/jL/lt St/TJ/js CJ/Pc/jp jJ Tw/WV/vt}
\entry{10_{145}}{19-PH}{GSZXFCDYUP}{UdCfPuYsFcxZDpSGzXgy}
\values{p}{2 6 9 1 13 8 5 12 4 11 3 0 10 7 14}
\values{a}{13845 11945 15155 10421 15103 11025 16457 10197 15563 11667 14079 11525 14283 12805 12873}
\values{R}{OT/ot QV/qv HI/hi $\Psi$$\Omega$/$\psi$$\omega$ JK/jk AC/aL/cl AB/ab MN/nR/rm Mm LP/Xp/xl LN/nl SW/rs/wR}
\values{}{Ef/FR/re EP/Sp/se Ee Uy/YR/ru rR Xz/ZW/wx Cd/DW/wc wW Cg/XG/xc DZ/dg/zG SG/Ug/su}
\values{}{GS/sY/yg}
}

\newcommand{\paperTitle}{Folded ribbonlength of the figure-eight knot}
\newcommand{\paperAuthor}{Maksym Yaromych}
\hypersetup{pdftitle={\paperTitle},pdfauthor={\paperAuthor},
 pdfkeywords={folded ribbonlength, figure-eight knot, three-page presentation}}
\newcommand{\Rib}{\operatorname{Rib}}
\newcommand{\len}{\operatorname{len}}
\newcommand{\done}{\unskip\nobreak\hfill\hbox{\rule{4.5pt}{4.5pt}}\par}
\newcommand{\partitle}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\fcap}[2]{\par\smallskip{\small\noindent\textbf{Figure #1.} #2\par}}
\newcommand{\source}[1]{\href{https://arxiv.org/abs/#1}{arXiv\hspace{.25em}#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\entry}[4]{\par\vspace{6pt}\hrule height .3pt\relax\vspace{3pt}%
\noindent\makebox[32pt][l]{$#1$}\textnormal{Last word}\enspace\texttt{#4}\hfill
\textnormal{Read}\enspace\texttt{#2}\qquad\textnormal{Tuple order}\enspace\texttt{#3}\par}
\newcommand{\values}[2]{\noindent\makebox[21pt][l]{\normalfont\small $#1$}\texttt{#2}\par}
\DeclareMathSizes{8}{8}{7}{5}
\DeclareMathSizes{9}{9}{7}{5}
\title{\paperTitle}
\author{\paperAuthor}
\date{}
\begin{document}
\DeclareFontShape{T1}{lmr}{m}{it}{<->ec-lmri10}{}
\DeclareFontShape{T1}{lmr}{m}{n}{<->ec-lmr10}{}
\DeclareFontShape{T1}{lmr}{bx}{n}{<->ec-lmbx10}{}
\DeclareFontShape{T1}{lmr}{b}{n}{<->ec-lmbx10}{}
\begin{center}
{\LARGE\bfseries\color{ink}\paperTitle\par}
\vspace{10pt}
{\large\paperAuthor\par}
\end{center}
\begin{abstract}
We construct a family of unit-width folded annuli whose cores represent
the figure-eight knot. The twelve fold segments are pairwise disjoint.
The lengths tend to $4\sqrt3$, giving a counterexample to Conjecture~12
of Chen, Denne, K.~Patterson and T.~Patterson. We verify the knot type
by eight Reidemeister moves on the actual polygonal core. The same
construction gives upper bounds for six other knot types.
\end{abstract}

\section{The bound and the model}

Chen, Denne, K.~Patterson and T.~Patterson exhibit a folded ribbon of
ratio $8$ for the figure-eight knot $T_2=4_1$ and conjecture that this is
the infimum \cite[Corollary 11 and Conjecture 12]{CDPP}. We write
$\Rib(K)$ for their $\Rib([K])$. Thus
\[
 \Rib(K)=\inf\bigl\{\len(D)/w:\ D\text{ is a polygonal diagram of } K
 \text{ admitting a folded ribbon of width }w>0\bigr\}.
\]
The infimum ranges over diagrams and compatible folding information.
Either an annulus or a M\"obius band is allowed \cite[p.~2]{CDPP}.

\begin{theorem}\label{main}
For every $0<s\le1$ there is an allowed folded annulus of width one
with core $4_1$ and length $4\sqrt3(1+s/100)$. Consequently
\[
 \Rib(4_1)\le 4\sqrt3 < 8.
\]
\end{theorem}

Already $s=1$ gives $101\sqrt3/25<7$, since $3\cdot101^2<49\cdot25^2$.
The existence statement in Corollary~11 is unaffected. Our bound does
not establish whether the infimum is attained or determine its value.

\partitle{Admissibility}
We use the planar folded ribbon model of \cite[Definitions 2.2 and
2.5--2.7]{DKTZ} and \cite[Definition 8]{DHLM}. Straight fold segments
through successive vertices act as mirrors. The map is a piecewise linear
path isometry, locally injective away from folds. The fold segments must
be disjoint. On pairs of distinct material points with the same image,
one needs a continuous comparison with values in $\{+1,-1\}$, antisymmetric
and transitive, consistent with the folding choices and the crossings of
the core. This is a zero-thickness model.

\partitle{Relation to triangular stacks}
The use of equilateral triangles in a rotated three-page presentation
is due to Yoo \cite[Section 3, Lemma 4]{Yoo}. His length scale is
$m\sqrt3$ for $3m$ arcs. We use that idea with an explicit layer order.
If one simply superimposes the triangles, several folds coincide.
We assign different displacements to their centres, so that outer folds
clear every intervening panel. We then read the core directly from the
resulting coordinates. This avoids any need to apply the alternating-link
theorem with a bipartite dual graph in \cite{Yoo}.

\begin{center}
\begin{minipage}{.34\linewidth}\centering\initialGrid\end{minipage}%
\begin{minipage}{.60\linewidth}
\small\noindent\textbf{The core before simplification.}
The figure shows a planar redrawing of the fifteen crossings of the
twelve-panel example. The auxiliary right angles do not represent folds.
The letters are those of Section~3. The first move cancels F and K.
Five type~II moves, one type~I move and two type~III moves suffice to
reach the four-crossing diagram. The only knot identification used in
the proof of Theorem~1 is an explicit match of planar diagrams.
\end{minipage}
\end{center}
\clearpage
\section{Separating the folds}
Index $n$ panels and their folds cyclically from zero, where $3\mid n$ and
$n\ge6$. Fold $i$ joins panels $i$ and $i+1$. Its side is $i\bmod3$.
A permutation $p$ lists the panels from bottom to top. Write $h_i$ for the
rank of panel $i$, so $p_{h_i}=i$, and put
\[
 I_i=[\min(h_i,h_{i+1}),\max(h_i,h_{i+1})].
\]
Choose positive numbers $a_i$ and put $d_i=a_i+a_{i-1}$. On each side we require
\begin{enumerate}
\setlength{\itemsep}{0pt}\setlength{\topsep}{0pt}
\item the intervals to be disjoint or strictly nested in pairs,
\item the $a_i$ to be distinct and the $d_i$ to be distinct,
\item $d_i>d_k$ whenever $I_i$ strictly contains $I_k$ on that side.
\end{enumerate}
Let $E_i$ have length $1/\sqrt3$ and argument $2\pi i/3$.
Write $F_i=E_i+E_{i+1}$ and $N_i=E_i-E_{i+1}$. For
$0<2\delta\max_i a_i<1$, set
\begin{equation}\label{centres}
 r_i=\tfrac13+\delta a_i,\qquad C_i=r_iE_i-r_{i-1}E_{i+1},
 \qquad S_i=C_i+[-1,1]F_i .
\end{equation}
\begin{lemma}\label{family}
Under these conditions the $S_i$ are the folds of a unit-width ribbon
with the prescribed order, core vertices $C_i$ and length
$(n+3\delta\sum_i a_i)/\sqrt3$. The core is regular.
\end{lemma}

\noindent\emph{Proof.}
Since $E_{i-1}+E_i+E_{i+1}=0$, subtraction gives
\[
 C_i-C_{i-1}=q_iE_i,\qquad q_i=r_i+r_{i-1}+r_{i-2}>1.
\]
The unit normal $N_i$ is perpendicular to $F_i$, and
$N_i\cdot E_i=1/2$. Reflection in the line of $S_i$ sends $E_i$ to
$E_{i+1}$. The interior angle is $60^\circ$ and $|S_i|=2/\sqrt3$.
\begin{center}\stripdrawing\end{center}
\fcap{1}{One even panel in the material strip and its planar image.
The short edge is exaggerated. The dashed line is the material core.}

\partitle{Material coordinates}
Use $(t/\sqrt3,z)$, $|z|\le1/2$, and stations
$b_0=0$, $b_{i+1}=b_i+q_i$. For $U_i$ the counterclockwise quarter-turn
of $\sqrt3 E_i$, map panel $i$ by
\begin{align*}
 b_i-(-1)^iz \le t &\le b_{i+1}+(-1)^iz,\\
 (t/\sqrt3,z)&\longmapsto C_{i-1}+(t-b_i)E_i+(-1)^izU_i .
\end{align*}
This is an isometry. The two longitudinal edges have lengths
$(q_i\pm1)/\sqrt3$. Since $E_i+U_i=2F_i$ and $U_i-E_i=-2F_{i-1}$, both
incident panels send fold $i$ to $C_i+2(-1)^izF_i$. After one period the
coordinate $z$ acquires the factor $(-1)^n$. A perpendicular cut at
$t=q_0/2$ lies inside panel zero and hence gives a rectangular strip
closing to an annulus for even $n$ and a M\"obius band for odd $n$.
Summing $q_i/\sqrt3$ gives the asserted length.

\clearpage
\partitle{Separation}
The support $N_i\cdot C_i$ is $1/3+\delta d_i/2$. For $k\ne i$ and
$g_{ik}=\min_{x\in S_k}N_i\cdot(C_i-x)$ one has
\begin{equation}\label{gap}
 \frac{2g_{ik}}{\delta} =
 \begin{cases}
 d_i-d_k & k\equiv i,\\
 d_i+a_k & k\equiv i+1,\\
 d_i+a_{k-1} & k\equiv i-1
 \end{cases}
 \qquad(\bmod\,3).
\end{equation}
Indeed $N_i$ has dot products $1/2,-1/2,0$ with $E_i,E_{i+1},E_{i-1}$.
The first case separates parallel supports, and the other two are positive.
Thus all fold segments are disjoint. If a rank is strictly inside $I_i$,
either end fold of that panel on side $i\bmod 3$ must be nested in $I_i$
by condition~1. Condition~3 then gives a positive gap. Both end folds and their convex hull lie in the open inner half-plane of $S_i$.

\partitle{Continuity}
Assign to a material point $x$ the closed interval $J(x)$ spanned by the
ranks of all panels containing it. This is a singleton off the folds.
If $x\ne y$ have the same image, $J(x)$ and $J(y)$ are disjoint. Indeed,
each panel is injective, distinct folds do not meet, and intermediate panels
miss the fold. Declare $x$ above $y$ when $\min J(x)>\max J(y)$.
This order is transitive and gives an antisymmetric comparison.
Because the closed panels form a finite family, all sufficiently nearby
$x'$ have $J(x')\subseteq J(x)$. The comparison is therefore locally
constant on coincident pairs of distinct points. It extends the stated
panel order to every overlap, including fold endpoints.

\partitle{Crossings}
Fix a side $j$. In the positively oriented basis $(E_j,E_{j+1})$, translate
the origin to $N_j/3$ and divide coordinates by $\delta$. For $i,k\equiv j\pmod3$,
$C_i$ has coordinates $(a_i,-a_{i-1})$. Panel $i$ arrives from the left
and panel $k+1$ leaves $C_k$ upwards. For $i\ne k$ they cross precisely if
\begin{equation}\label{test}
 a_i>a_k,\qquad a_{i-1}<a_{k-1}.
\end{equation}
The required travel from the two ends in $E$ units is
$\delta(a_i-a_k)$ and $\delta(a_{k-1}-a_{i-1})$, each less than $1/2$.
This accounts for every nonparallel pair in one order. Distinct coordinates
on each side exclude coincident parallels and vertex contacts.
The two end regions on a given panel are disjoint since $q_i>1$, so no
triple point occurs. Crossing order is independent of $\delta$.\done

\section{The twelve-panel example}
Take $p=(\layerList)$, $\delta=s/\ScaleDen$, $0<s\le1$.
Here are the ranks and offsets in index order.
\begin{center}\small
\begin{tabular}{@{}l*{12}{r}@{}}\toprule
\rankRows\bottomrule\end{tabular}\par
\vspace{6pt}\arcdrawing
\end{center}
\fcap{2}{An arc labelled $i$ joins the ranks of panels $i$ and $i+1$.
The outer arc has larger $d$ in every nesting.}

\clearpage
The table and Figure~2 verify all three conditions of Lemma~\ref{family}.
The smallest gap to an intermediate panel over the \middleCount\ incidences
is $(d_8-d_2)\delta/2=\gapRatio\delta=s/\gapDen$ by~\eqref{gap}.
Since $\sum a_i=\sumA$, the length is
\[
 (12+3\cdot\sumA\,s/\ScaleDen)/\sqrt3=4\sqrt3(1+s/100).
\]
It remains to identify the core.
\begin{center}\corners\end{center}
\fcap{3}{The three corners from~\eqref{test}, with coordinates spaced by
rank. Match each outgoing panel number to the same incoming number at the
next corner. Dots are fold centres. A break marks the lower strand.}

\partitle{Recording a diagram}
At each crossing the higher rank passes over. Name crossings A, B, \ldots\ by lexicographic order of the sorted pair of
panel numbers. Read the oriented core in panel order, with capitals for
overpasses and lowercase for underpasses. A crossing is positive here
when $\det(\text{over},\text{under})>0$, equivalently when the horizontal
strand in Figure~3 passes over. The word and its positive letters are
\[
 \texttt{\initialWord}\,,\qquad \texttt{\positive}.
\]
These data determine the whole diagram on the sphere. At a positive
crossing the counterclockwise ports are over-out, under-out, over-in,
under-in. At a negative crossing interchange the two under ports.

\partitle{Verifying a local move}
From an arrival port take the next counterclockwise port and follow that
edge. This traces a face. Each set of two-letter blocks in Figure~4 forms
one such circuit, reading an edge backwards if necessary. For example,
in step~5 follow \texttt{MC} backwards, \texttt{me} forwards and
\texttt{cE} backwards. The diagram is connected. Each indicated simple
face bounds an empty disk on the sphere.

A one-edge face is removed by type I. In each two-edge face one strand is
over at both crossings and the other is under at both, allowing type II.
In a three-edge face the blocks must be over-over, mixed and under-under.
Slide the top strand past the lower crossing by type III. Delete the
affected letters for types I and II. For type III reverse each of the
three blocks in place, keeping every crossing sign. All words are cyclic.

\partitle{Identification}
Figure~4 gives \texttt{\lastWord}. Start at its fourth visit to obtain
\texttt{\finalWord}, with M and N positive and J and L negative.
Number incoming arcs from 1 in that order and read counterclockwise from
each incoming underpass. For M, N, J, L the tuples are
\[
 \finalPD.
\]
They agree exactly with the planar diagram of $4_1$ in \cite{Atlas}.
The matching preserves arc pairings, cyclic orders and overpasses,
so extends over the faces of the sphere. This proves the identification
without a knot-recognition oracle. Taking $s\downarrow0$ proves
Theorem~\ref{main}. The degenerate case $s=0$ is excluded.\done

\clearpage
\begin{center}
{\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrcll@{}}
\toprule
Step & Type & Local change & Face edges & Word after the move\\
\midrule
\moveRows
\bottomrule
\end{tabular}}
\end{center}
\fcap{4}{Eight Reidemeister moves on the core. Green passes above blue, with orange between
them in the slides. The moves identify the core. The ribbon geometry stays fixed.}

\begin{center}
\begin{minipage}{.32\linewidth}\centering\terminal\end{minipage}%
\begin{minipage}{.61\linewidth}
\fcap{5}{Terminal diagram. Starting on arc 1, follow the arrows to
read \texttt{\finalWord}. For example, the underpass at M runs from arc
4 to 5 and the overpass runs from 1 to 2. This gives $(4,2,5,1)$.}
\end{minipage}
\end{center}

\section{Further examples}
For the appendix data take $\delta=ns/(300\sum a_i)$, $0<s\le1$.
Then $2\delta\max a_i<1$ and the length is $n(1+s/100)/\sqrt3$.
Lemma~\ref{family} and the listed moves give Table~1. Mirrors have the same bounds.
\begin{center}\small
\begin{tabular}{@{}lrrrcrrr@{}}
\toprule
Knot & $n$ & Bound & Gap at $s=1$ & Crossings & I & II & III\\
\midrule
\extraRows
\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Table 1.} Minimum clearance to an intermediate panel, initial crossings and move counts.}

\clearpage
\section{A finite enumeration of layer orders}
To give the search context, consider only permutations whose three
classes of intervals satisfy condition~1. Interpret these as a book
diagram. Place the panels on the binding in rank order and connect
$i$ to $i+1$ on page $i\bmod3$. Noninterleaving gives disjoint arcs
on each page. These are combinatorial counts. The proof of
Theorem~\ref{main} uses only its displayed example.

\partitle{Counting convention}
Identify permutations differing by adding a multiple of three to all
labels modulo $n$. The action is free, as the bottom label shows.
Adding an arbitrary constant permutes the pages cyclically, so one
can anchor the bottom label at zero and then multiply the counts by
three. Traversal reversal and height reversal are retained.
We count knot types up to mirror image.

\partitle{Procedure}
Scan ranks from the bottom, trying each unused label. Maintain one stack
of open intervals on each page. At the first endpoint of an interval
push its label. At the second endpoint that label must be on top, so
pop it or reject. An out-of-order closure is exactly an interleaving.
This visits each allowed anchored order once.

Compactify the binding to a circle. Draw two pages as chords inside,
with the first page above the second, and draw the remaining page outside.
Chords cross when their four endpoints alternate. For a chord from $u$ to $v$, read the endpoints of chords crossing it along the counterclockwise boundary arc from $u$ to $v$. This gives their crossing order because chords in the other page are disjoint. For the three choices of outside page select a diagram with
fewest crossings. Search type I and II deletions and type III slides
until reaching a reference diagram. Every order in these two sizes
reached a reference.
\begin{center}\small
\begin{tabular}{@{}crrrrrr@{}}
\toprule
$n$ & Anchored & Unknot & $3_1$ & $4_1$ & $5_2$ & Total\\
\midrule
\censusRows
\bottomrule
\end{tabular}
\end{center}
{\small\noindent\textbf{Table 2.} The four knot columns count orders
modulo shifts by three. They sum to three times the anchored column.}

\partitle{Scope and reproducibility}
The supplementary scripts \texttt{verify.py} and \texttt{count.py} use
only the Python standard library. They are in the folder \texttt{figure-eight} of
\url{https://github.com/makxs312/short-moebius-bands}. The first replays the geometric and
diagram certificates. The second regenerates Table~2. The finite count
gives no general lower bound for folded ribbonlength. We do not assert
that all the counted orders admit the displacements in Lemma~\ref{family}.

\partitle{Provenance and use of AI}
Maksym Yaromych supplied the initial layer orders and proposed testing the figure-eight candidate. He attributes its discovery by enumeration to Claude Opus 5.6. The OpenAI assistant referred to as Astra developed
the separated-fold coordinates, wrote checking software, verified the
examples computationally and drafted the text and figures. All checks were internal to the project.
In the last one Claude Opus 5.6 wrote its own exact checker from unlabelled input data
before it read the paper. It obtained the same admissibility verdicts, knot types and counts.
No human expert has reviewed the work.

\clearpage
\appendix
\section{Certificates for the six other bounds}
Each block lists the order $p$ from bottom to top, the offsets $a$ in
panel order, and a sequence $R$ of moves. Use~\eqref{test} to generate
the crossings. To name them, sort the two panel numbers at each crossing,
then sort these pairs lexicographically. After Z use $\Psi,\Omega$,
with lowercase $\psi,\omega$. The rank $h_i$ is the position of $i$
in $p$ starting at zero.

For a panel, read the crossings near its start from bottom to top in
the corresponding corner, then the ones near its end from left to right.
Concatenate in panel order, including all visits to panel zero first.
On line $R$ a space separates moves. The slash separates the directed
edges of one face. A move with one, two or three edges has the corresponding
type. Use the face test and rules of Figure~4. When swapping a pair across
the cyclic seam, exchange the first and last entries in place.

Compare the last word with the Atlas diagram \cite{Atlas}. The number
in the Read field is the starting visit, counted from one. The sign specifies
forward or backward traversal. P reflects the plane and negates crossing
signs. H reverses heights, swaps case and negates signs. The combination
PH is a spatial rotation. Number the incoming arcs from one as in
Figure~5. The last field gives the crossing names in the order of the Atlas
tuples. This specifies the complete correspondence, including handedness.
\par\smallskip
\begingroup
\setlength{\parskip}{0pt}
\footnotesize
\appendixRows
\endgroup
\par\medskip
\noindent\textit{Example.} For $5_2$ the last word is
\texttt{oCdIcOnDiN}. Reading forwards from visit seven gives
\texttt{nDiNoCdIcO}. The five crossings in order N,I,O,C,D give
\[
 (1,4,2,5),\quad(3,8,4,9),\quad(5,10,6,1),\quad(9,6,10,7),\quad(7,2,8,3).
\]
\end{document}